\documentclass[11pt,oneside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[letterpaper,textwidth=6.1in,textheight=9.1in,centering]{geometry}
\usepackage[hidelinks,pdftitle={Asymptotically sharp democratic fair division for two groups}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\loss}{L_c}
\newcommand{\cset}{\binom{V}{c}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\title[Democratic fair division for two groups]{Asymptotically sharp democratic fair division\\ for two groups}
\author{Zijun Meng}
\date{27 December 2026}
\begin{document}
\begin{abstract}
Two groups divide a finite set of goods. Each person names $c$ distinct goods
and is satisfied if their group receives at least one of them. A fair coin
for each good leaves an expected fraction $2^{-c}$ of each group unsatisfied.
We give a deterministic allocation in which both fractions are at most
$(1+20/c)2^{-c}$. The leading constant is sharp, even for identical groups.
The proof tracks how many goods in each surviving request have already
been assigned. This permits a sequence of choices that reduces the larger
conditional loss while controlling the smaller one.
\end{abstract}
\maketitle
\vspace{-1.1\baselineskip}

\section{The guarantee}
Suppose two groups, Red and Blue, must divide a collection of books.
Each reader lists $c$ titles and wants access to at least one of them.
A book goes to just one group, where all its members can read it.
How small can we make the fraction of disappointed readers in the worse-off
group?

Let $V$ be the finite set of goods and $1\le c\le |V|$. Let $r_T$ and
$b_T$ be the shares of Red and Blue, respectively, who request the set
$T\in\cset$. We allow arbitrary nonnegative real weights with
$\sum_T r_T=\sum_T b_T=1$. For $A\subseteq V$ write
$w(A)=\sum_{T\subseteq A}w_T$ for either weight, summing over requests.
If Red receives $P$ and Blue receives $Q=V\setminus P$, the two losses are
$r(Q)$ and $b(P)$. In particular, a request split between the groups
causes no loss to either one.

\begin{theorem}\label{main}
For any two such weights, there is a partition $V=P\sqcup Q$ with
\[
  \max\{r(Q),b(P)\}\ \le\ \frac{1+20/c}{2^c}.
\]
\end{theorem}
Let $\loss$ be the least loss bound valid for every finite instance with
request size $c$. Thus $h_c=1-\loss$ is the guaranteed fraction satisfied
in each group. The complete family of requests gives $\loss\ge 2^{-c}$
\cite[Proposition~3.3]{ss}. Consequently
\begin{equation}\label{range}
  1\le 2^c\loss\le 1+\frac{20}{c},
  \qquad \lim_{c\to\infty}2^c(1-h_c)=1.
\end{equation}

Segal-Halevi and Suksompong \cite[Theorem~3.17]{ss} obtained
$\loss\le 2/(2^c+1)$ for democratic $1$-of-best-$c$ fairness.
Ireland \cite[Corollary~1.5]{ireland} improved the asymptotic upper
bound on $2^c\loss$ to $8/5+o(1)$ and asked whether $\loss=2^{-c}$
for every $c\ge4$. Equation~\eqref{range} settles the leading term.
The exact question remains open. For $c=3$ the stronger bound
$L_3\le1/6$ is known \cite{ireland}, and a loss of at most $1/7$ is
possible with at most thirteen distinct requests \cite{triples}.

\subsection*{Why the constant is sharp}
Give each group one person for each $c$-subset of $2m$ goods, with $m\ge c$.
Some group receives at least $m$ goods, so the other loses at least
\[
 \frac{\binom{m}{c}}{\binom{2m}{c}}
 =\prod_{j=0}^{c-1}\frac{m-j}{2m-j}
 \ \ge\ 2^{-c}\left(1-\frac{c}{m}\right)^c
 \ \ge\ 2^{-c}\left(1-\frac{c^2}{m}\right).
\]
The last step uses Bernoulli's inequality. Letting $m$ grow with $c$
fixed gives the lower bound in~\eqref{range} even for identical groups.

\newpage
\section{Keeping track of a partial allocation}\label{state}
A fair coin toss for each good sends all $c$ goods of a given request
to the opposite group with probability $2^{-c}$. Averaging the sum of the
two losses therefore gives $2^c\loss\le 2$. To reduce the factor $2$ to
$1+o(1)$ we track the two conditional expectations separately, multiplying
each by $2^c$ so that both start at one.

At an intermediate stage let $P$ and $Q$ contain the goods already
assigned to Red and Blue, respectively, and let $U$ contain the
unassigned goods. For a request $T$ put
\[
 j_T=c-|T\cap U|,\qquad
 f_T=2^{j_T}b_T\,\mathbf 1_{\{T\cap Q=\varnothing\}},\qquad
 g_T=2^{j_T}r_T\,\mathbf 1_{\{T\cap P=\varnothing\}} .
\]
A Blue request still at risk has all its $j_T$ assigned goods in $P$.
It fails with probability $2^{-(c-j_T)}$ under independent fair choices
for the remaining goods. Thus
\[
 x=\sum_T f_T,\qquad y=\sum_T g_T
\]
are the scaled conditional losses of Blue and Red. At the end they are
$2^c b(P)$ and $2^c r(Q)$.

For $i\in U$ write $\alpha_i=\sum_{T\ni i} f_T$ and $\beta_i=\sum_{T\ni i} g_T$.
Thus $0\le \alpha_i\le x$ and $0\le \beta_i\le y$.
Assigning $i$ to Red doubles $f_T$ and sets $g_T$ to zero on requests containing
$i$. Assigning it to Blue reverses the two effects. The new losses are
\begin{equation}\label{moves}
  (x+\alpha_i,y-\beta_i)\quad\text{for Red},\qquad
  (x-\alpha_i,y+\beta_i)\quad\text{for Blue}.
\end{equation}
We call $\alpha_i,\beta_i$ the gains. Giving $i$ to Red can only decrease the
remaining $\beta$-gains, and giving it to Blue can only decrease the
remaining $\alpha$-gains.

\subsection{Counting the assigned goods}
Define
\[
 u=\frac1c\sum_T j_T f_T,\qquad v=\frac1c\sum_T j_T g_T .
\]
For example, if $c=3$ and two goods of a Blue request $T$ have gone
to Red, the request contributes $4b_T$ to $x$ but only to one remaining
gain. In general, counting incidences with $U$ gives
\begin{equation}\label{sum}
   \sum_{i\in U}\alpha_i=c(x-u),\qquad
   \sum_{i\in U}\beta_i=c(y-v).
\end{equation}
In particular, $u,v\ge0$. Giving a good to Red can only decrease $v$,
since every affected $g_T$ vanishes. The analogous assertion holds for
$u$ when Blue receives a good.

\subsection{The last choices}
We use the alternating argument of Ireland \cite[Lemma~2.1]{ireland}
in the following form.
\begin{lemma}\label{turn}
If $x,y\le K$ and $y+\beta_i\le K$ for every $i\in U$, the allocation can
be completed with both scaled losses at most $K$.
\end{lemma}
\begin{proof}
If $U$ is nonempty give Blue a good $i$ maximizing $\alpha_i$. Now
$y'=y+\beta_i\le K$, while $x'=x-\alpha_i\le K$ and $x'+\alpha'_j\le x\le K$
for every remaining $j$. The hypotheses hold with the roles reversed.
Induction on $|U|$ finishes the proof.
\end{proof}

\section{A potential for large gains}\label{large}
If $y$ is too large, we would like to keep giving goods to Red.
By \eqref{sum}, the amount by which we can reduce $y$ depends on
$y-v$. We will first secure the inequality $xy+v\le1$ whenever $y>1$.
This will let us pay for the increase in $x$ in the next section.

Set $\tau=10/c$. Starting with $U=V$, as long as some good has
$\alpha_i+\beta_i>\tau$, take any such good and choose the assignment with the
smaller value of
\begin{equation}\label{pot}
   \Phi=9(x+y)-(x-y)^2+10(u+v).
\end{equation}
Ties may be broken arbitrarily. The negative square rewards the choice
of a good with large combined gain. The last term accounts for the
incidences lost when we assign it.

\begin{lemma}\label{invariant}
Throughout these choices we have $\Phi\le18$ and $x+y\le3$.
\end{lemma}
\begin{proof}
Initially $(x,y,u,v)=(1,1,0,0)$. Consider the two assignments of a
good $i$ and put $d=\alpha_i+\beta_i$. Their average value of $x+y$ is unchanged.
The two new differences are $x-y+d$ and $x-y-d$, so the square
increases by $d^2$ on average.

For each affected request $j_T$ increases by one and each of $f_T,g_T$
is either doubled or set to zero, with its old value as the average.
The average increase in $u+v$ is therefore $d/c$. Hence
\[
   \frac{\Phi_{\rm Red}+\Phi_{\rm Blue}}{2}
       =\Phi-d(d-\tau)<\Phi.
\]
In particular the chosen value is strictly less than $18$.
If $x+y\le3$ before this choice, the new sum $s$ is at most $6$,
since neither loss more than doubles. The new potential is at least
$9s-s^2$, which is at least $18$ on $[3,6]$. Thus $s<3$.
\end{proof}

\begin{lemma}\label{budget}
At any state with $\Phi\le18$ and $x+y\le3$, if $y\ge1$ then
$xy+v\le1$. If $x\ge1$ then $xy+u\le1$.
\end{lemma}
\begin{proof}
Suppose $y\ge1$. Write $s=x+y$ and $z=y-x$, so $1\le s\le3$.
We have $10v\le18-9s+z^2$ and $4xy=s^2-z^2$.
If $s\ge2$, it follows that
\[
  4(1-xy-v)\ge (s-2)(7-s)+6v\ge0 .
\]
If $1\le s\le2$, then $z=2y-s\ge 2-s$, so
\[
  10(1-xy-v)
   \ge -8+9s-\tfrac52 s^2+\tfrac32 z^2
   \ge (2-s)(s-1)\ge0 .
\]
Interchanging the groups proves the other assertion.
\end{proof}

\section{Reducing the larger loss}\label{proof}
\begin{proof}[Proof of Theorem~\ref{main}]
When the procedure in Section~\ref{large} stops, every remaining
$\alpha_i,\beta_i$ is at most $\tau$. Exchange the names of the groups if
necessary so that $x\le y$. Our target is $K=1+2\tau$.
If $y\le1$, Lemma~\ref{turn} applies immediately.

Suppose $y>1$. Fix $H$ equal to the \emph{current} value of $v$.
By Lemmas~\ref{invariant} and~\ref{budget}, $xy+H\le1$. In particular,
$H\le1$, $x\le1$ and
\begin{equation}\label{shift}
                  x(y-H)\le1-H.
\end{equation}
We now give goods only to Red until $y\le1+\tau$. Throughout this
part of the construction $H$ stays fixed, $v\le H$, and the remaining
$\beta_i$ stay at most $\tau$.

Whenever $y>1+\tau$, choose a good $i\in U$ with
\begin{equation}\label{pick}
                  \alpha_i(y-H)\le x \beta_i .
\end{equation}
Such a good exists. Indeed $\sum_{i\in U}\beta_i=c(y-v)>0$, and by
\eqref{sum}
\[
 \sum_{i\in U} \alpha_i(y-H)
    =c(x-u)(y-H)\le cx(y-v)=\sum_{i\in U}x\beta_i .
\]
After assigning $i$ to Red we have $y'=y-\beta_i>1$ and
\[
 x'(y'-H)=(x+\alpha_i)(y-\beta_i-H)
   =x(y-H)+\alpha_i(y-H)-x\beta_i-\alpha_i\beta_i\le x(y-H).
\]
Hence \eqref{shift} persists, and $x'\le1$ since $y'-H>1-H\ge0$.

Each step removes a good, so we reach $x\le1$ and $y\le1+\tau$.
Now $y+\beta_i\le 1+2\tau$ for every remaining good. Lemma~\ref{turn}
completes the allocation. Dividing both losses by $2^c$ proves the claim.
\end{proof}

\subsection{Implementation}
At each step a scan of the requests gives the gains, and one more scan
suffices to compare the two values of $\Phi$ when needed. There are
$|V|$ steps. For rational weights all comparisons can be made exactly.

\subsection{The same requests in both groups}
If $r=b$, the theorem gives a partition of any weighted $c$-uniform
hypergraph in which the weight of edges contained in each part is at
most $(1+20/c)2^{-c}$ times the total weight. In particular, repeated
edges are allowed. No bound on the maximum degree is required.

\section*{Formal verification}
The Lean~4.34.1 formalization uses mathlib. The theorem
\texttt{FairShare.fair\_share} covers arbitrary finite request families
with nonnegative real weights and proves Theorem~\ref{main}.
\texttt{FairShare.sharp\_bounds} proves both bounds in \eqref{range}
for the infimum of all universal loss guarantees, and
\texttt{FairShare.asymptotic} gives the limit in epsilon form.
The proofs use the standard Lean axioms of propositional extensionality,
classical choice and quotient soundness.

\section*{Use of artificial intelligence}
GPT-6.3 Astra is used to assist in this project, including selecting this question, developing the argument,
searching for the cuts, writing the verification code and drafting the text.

\end{document}